\documentclass[11pt,a4paper]{article}
\usepackage[margin=29mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[hidelinks]{hyperref}
\IfFileExists{microtype.sty}{\usepackage{microtype}}{}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\R}{\mathbb R}
\newcommand{\n}[1]{\lVert #1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\BM}{d_{\mathrm{BM}}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\E}{\mathbb E}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\SEP}{\operatorname{SEP}}
\hypersetup{pdfauthor={Siyuan Li},pdftitle={Optimal linear distortion of l1 in Schatten classes in every dimension}}
\title{Optimal linear distortion of \texorpdfstring{$\ell_1$}{l1} in Schatten classes\\
in every dimension}
\author{Siyuan Li}
\date{}
\begin{document}
\maketitle
\vspace{-2em}
\begin{abstract}
We determine, up to universal constants, the least distortion of a
linear embedding of $\ell_1^m$ into the real Schatten class $S_p^n$
for $1\le p\le2$ and $1\le m\le n^2$.
For $m$ a fixed proportion of $n^2$ strictly between zero and one,
the order is $n^{3/2-1/p}$. This disproves Naor's Conjecture~72
for $1\le p<2$ and all proportions strictly between zero and one.
For $n^2/2\le m\le n^2$ we obtain the order
$n/(1+n^{1/p-3/2}\sqrt{n^2-m})$ with absolute constants.
The upper bound follows by imposing independent Gaussian constraints
on each row. The lower bound near full dimension comes from
projecting a random rank-one matrix onto the image of the embedding.
We also give an explicit construction at $p=1$ in half the
ambient dimension. This second proof of the negative answer is
formalized in Lean~4.
\end{abstract}

\section{The distortion formula}

Let $S_p^n$ be the real $n\times n$ matrices with the $\ell_p$ norm
of their singular values. For $1\le m\le n^2$ define
\[
 D_p(m,n)=
 \inf_{\substack{X\subseteq S_p^n\\\dim X=m}}\BM(\ell_1^m,X),
 \qquad
 \BM(E,F)=\inf_{T:E\to F}\n{T}\n{T^{-1}},
\]
where $X$ ranges over linear subspaces and $T$ over linear
bijections. We write $\n{\cdot}_F$ for the Frobenius norm and
$\n{\cdot}_{\op}$ for the Euclidean operator norm.

\begin{theorem}\label{main}
Let $1\le p\le2$, $1\le m\le n^2$ and set
\[
 a=\frac1p-\frac12,\qquad
 \eta=1-\frac{m}{n^2},\qquad
 M=\max\left\{m^{1-1/p},\frac{\sqrt m}{1+n^a\sqrt{\eta}}\right\}.
\]
Then
\begin{equation}\label{bounds}
 \frac13 M\le D_p(m,n)\le101 M .
\end{equation}
For $m\le n$ one has $D_p(m,n)=m^{1-1/p}$.
For $p=2$ one has $D_2(m,n)=\sqrt m$ for every $m$.
\end{theorem}

Naor \cite[Conjecture~72, p.~40]{Naor} asked whether $m\ge\delta n^2$
forces $D_p(m,n)\ge c(p,\delta)n$ for each $1\le p\le2$ and
$0<\delta\le1$, with $c(p,\delta)>0$.
For fixed $\delta<1$ in this range take $m=\lceil\delta n^2\rceil$.
Then $m\ge n$ and $\eta\ge(1-\delta)/2$ for all sufficiently
large $n$. Theorem~\ref{main} gives
\[
 D_p(m,n)\asymp_\delta n^{3/2-1/p},
\]
since $m^{1-1/p}=\sqrt m\,m^{-a}\le\sqrt m\,n^{-a}$.
Thus $D_p(m,n)/n\to0$ for every fixed $p<2$.
The conjectured lower bound holds for $\delta=1$ and for $p=2$.

For $m\ge n^2/2$ the theorem gives
\[
 D_p(m,n)\asymp
 \frac{n}{1+n^{1/p-3/2}\sqrt{n^2-m}},
\]
with universal constants. Indeed $m\ge n$ in this range, so the
first term of $M$ is at most twice the second.
In particular, within this range the distance is of order $n$ when
$n^2-m\le n^{3-2/p}$, recovering the full-dimensional estimate
recorded in \cite[(109)]{Naor}.

There is also a consequence for the separation modulus.
For $n\ge2$ and $m=\lfloor n^2/2\rfloor$
the upper bound provides a linear embedding of $\ell_1^m$ into
$S_p^n$ with distortion at most $C n^{3/2-1/p}$ for a universal $C$.
Applying \cite[Lemma~67, (98)]{Naor} to the complete space
$\ell_1^m$ and this embedding, and using
$\SEP(\ell_1^m)\gtrsim m$ from \cite[(104)]{Naor}, we obtain
\[
 \SEP(S_p^n)\gtrsim \frac{m}{n^{3/2-1/p}}\asymp n^{1/2+1/p}.
\]
This recovers \cite[(108)]{Naor} by passing to a subspace.
The proof of Theorem~\ref{main} below is independent of these
separation results.

\paragraph{Proof outline.}
A rank-one matrix formed from two independent standard Gaussian
vectors loses a fraction $\eta$ of its expected squared Frobenius
norm under orthogonal projection onto $X$. Testing the inverse
embedding on the projected matrix gives the second term of $M$
near full dimension. For the upper bound in the range $m>n$
and $\eta n\ge2$, we constrain each row to lie in the kernel of
an independent Gaussian matrix. The key estimate bounds the sum of
the row lengths by the trace norm times a constant of order
$\eta^{-1/2}$. This controls the sum of the absolute values of the
coordinates in orthonormal bases of the row spaces.
Section~\ref{sec:explicit} gives a second construction, replacing
the random kernels by eigenspaces of anticommuting involutions.

\section{Lower bounds}

Fix a linear injection $T\colon\ell_1^m\to S_p^n$ with
$\n{T}=1$. Put $X=T(\R^m)$, $D=\n{T^{-1}}$ on $X$ and
$A_i=Te_i$, so $\n{A_i}_F\le\n{A_i}_{S_p}\le1$.

\subsection{Sums with random signs}
For independent uniform signs $\varepsilon_i\in\{-1,1\}$ set
$W=\sum_i\varepsilon_i A_i$. We have $\n{W}_{S_p}\ge m/D$ and
\[
 \E\n{W}_F^2=\sum_i\n{A_i}_F^2\le m,\qquad
 \n{W}_{S_p}\le n^a\n{W}_F .
\]
Consequently
\begin{equation}\label{euclidean}
 D\ge\sqrt m\, n^{-a}.
\end{equation}

We also need $D\ge m^{1-1/p}$. Put $q=p/2$.
For any positive semidefinite matrix $H$ and orthonormal basis
$(v_j)$, concavity gives
\begin{equation}\label{jensen}
 \tr(H^q)\le\sum_j\ip{v_j}{Hv_j}^q.
\end{equation}
Indeed the diagonal entries are averages of the eigenvalues with
a doubly stochastic matrix of weights given by squared entries of
an orthogonal change of basis.
Take an eigenbasis $(v_j)$ of $H=\sum_i A_i^{\mathsf T}A_i$.
By \eqref{jensen} applied to $W^{\mathsf T}W$ and scalar concavity,
\[
 \E\n{W}_{S_p}^p
 \le\sum_j(\E\n{Wv_j}_2^2)^q
 =\sum_j\ip{v_j}{Hv_j}^q=\tr(H^q).
\]
Stack the $A_i$ vertically to form $C$. Then $C^{\mathsf T}C=H$,
and $CC^{\mathsf T}$ has diagonal blocks $A_i A_i^{\mathsf T}$.
Its positive eigenvalues agree with those of $H$ with multiplicity.
Using an eigenbasis within each diagonal block in \eqref{jensen}
yields
\[
 (m/D)^p\le\tr\big((CC^{\mathsf T})^q\big)
 \le\sum_i\tr\big((A_i A_i^{\mathsf T})^q\big)
 =\sum_i\n{A_i}_{S_p}^p\le m .
\]
This proves $D\ge m^{1-1/p}$.

\subsection{Projection of a rank-one matrix}
Let $P$ be the orthogonal projection onto $X$ for the Frobenius
inner product. Represent the coordinate functionals of $T^{-1}$
by $B_i\in X$ in this inner product.
Then $1=\ip{B_i}{A_i}_F\le\n{B_i}_F$.

Take independent standard Gaussian vectors $g,h\in\R^n$ and
put $R=gh^{\mathsf T}/n$. Its entries have covariance
$n^{-2}I_{n^2}$ after vectorization, so
$\E\n{(I-P)R}_F^2=(n^2-m)/n^2=\eta$.
Since $R$ has rank at most one,
$\E\n{R}_{S_p}=\E(\n{g}_2\n{h}_2)/n\le1$. Thus
\begin{equation}\label{project}
 \E\n{PR}_{S_p}
 \le\E\n{R}_{S_p}+n^a\E\n{(I-P)R}_F
 \le1+n^a\sqrt\eta .
\end{equation}
For any real matrix $B$ of this size we have
\[
 \E|g^{\mathsf T}Bh|=\sqrt{2/\pi}\,\E\n{Bh}_2
 \ge (2/\pi)\n{B}_F.
\]
The equality follows by conditioning on $h$. For $B\ne0$ let
$\lambda_j$ be the squared singular values divided by $\n{B}_F^2$.
By orthogonal invariance, $\n{Bh}_2/\n{B}_F$ has the law of
$(\sum_j\lambda_j h_j^2)^{1/2}$, which dominates
$\sum_j\lambda_j|h_j|$ by concavity of the square root.
Since $PB_i=B_i$, it follows from \eqref{project} that
\[
 D(1+n^a\sqrt\eta)\ge \E\n{T^{-1}PR}_1
 =\frac1n\sum_i\E|g^{\mathsf T}B_i h|\ge\frac{2m}{\pi n}.
\]
For $m\ge n^2/2$ this gives
$D\ge(\sqrt2/\pi)\sqrt m/(1+n^a\sqrt\eta)$.
For $m<n^2/2$, \eqref{euclidean} gives the latter bound even with
$1/\sqrt2$ in place of $\sqrt2/\pi$, because $\sqrt\eta>1/\sqrt2$.
This completes the lower bound in \eqref{bounds}.

\section{Gaussian comparison}

We prove the form of Gordon's Gaussian comparison principle
\cite{Gordon} used below. We include the argument to specify the
direction of comparison and allow a deterministic shift.

\begin{lemma}\label{gordon}
Let $U_{st},V_{st}$ be centered Gaussian arrays on a finite
nonempty product $S\times T$. Suppose
\[
 \Cov(U_{st},U_{s't'})\ge\Cov(V_{st},V_{s't'})
\]
for all indices, with equality whenever $s=s'$. Then for every
deterministic array $c$,
\[
 \E\min_s\max_t(U_{st}+c_{st})
 \ \ge\ \E\min_s\max_t(V_{st}+c_{st}).
\]
\end{lemma}

\begin{proof}
We may take the arrays independent. For $\beta>0$ set
\[
 f_s(z)=\beta^{-1}\log\sum_t e^{\beta(z_{st}+c_{st})},\qquad
 f(z)=-\beta^{-1}\log\sum_s e^{-\beta f_s(z)} .
\]
Let $w_s$ be the normalized weights proportional to
$e^{-\beta f_s(z)}$ and $p_{st}$ the weights proportional to
$e^{\beta(z_{st}+c_{st})}$ within row $s$.
Then $\partial_{st}f=w_s p_{st}$. For $s\ne s'$ we have
\[
 \partial_{s't'}\partial_{st}f
 =\beta w_s w_{s'}p_{st}p_{s't'}\ge0 .
\]
Write $Z(u)=\sqrt u\,U+\sqrt{1-u}\,V$. For $0<u<1$,
differentiation and Gaussian integration by parts yield
\[
 \frac{d}{du}\E f(Z(u))
 =\frac12\sum_{\alpha,\gamma}
 \big(\Cov(U_\alpha,U_\gamma)-\Cov(V_\alpha,V_\gamma)\big)
 \E\,\partial_\alpha\partial_\gamma f(Z(u)),
\]
where $\alpha,\gamma$ range over pairs of indices.
Indeed, represent each array as a linear image of independent
standard normals, then apply
$\E[\xi h(\xi)]=\E h'(\xi)$ to each standard normal $\xi$
in the differentiated expectation. This identity follows by
integrating the Gaussian density by parts. The first two derivatives
of $f$ are bounded for fixed $\beta$, justifying these operations.
Each summand is nonnegative by the hypotheses and the mixed
derivative formula. Continuity at the endpoints gives
$\E f(U)\ge\E f(V)$. As $\beta$ tends to infinity the error in
approximating the shifted minimum of maxima is bounded by
$(\log|S|+\log|T|)/\beta$, which proves the assertion.
\end{proof}

\section{Gaussian constraints on the rows}

For a real matrix $Y$ denote its rows by $x_i^{\mathsf T}$ and set
$B(Y)=\sum_i\n{x_i}_2$.

\begin{lemma}\label{rows}
For $1\le l<n$ there exist $(n-l)$-dimensional subspaces
$U_1,\ldots,U_n$ of $\R^n$ such that
\begin{equation}\label{rowbound}
 B(Y)\le 50\sqrt{n/l}\,\n{Y}_{S_1}
 \qquad\text{whenever } x_i\in U_i\text{ for all }i.
\end{equation}
\end{lemma}

\begin{proof}
Let $G_i$ be $l\times n$ matrices, $g_i$ scalars,
$h_i\in\R^n$ and $k_i\in\R^l$, all with mutually independent
standard Gaussian coordinates. Put $r_i=\n{x_i}_2$.
Index the minimum by $Y$ in the trace norm unit ball and the maximum
by tuples $b=(b_i)_{i=1}^n$ of unit vectors in $\R^l$.
Consider the two processes
\begin{align*}
 U_{Y,b}&=\sum_i\big(\ip{G_i x_i}{b_i}+g_i r_i\big),\\
 V_{Y,b}&=\sum_i\big(\ip{h_i}{x_i}+r_i\ip{k_i}{b_i}\big).
\end{align*}
For a second index $(Y',b')$ the covariance of the first process
minus that of the second is
\[
 \sum_i\big(r_i r_i'-\ip{x_i}{x_i'}\big)
           \big(1-\ip{b_i}{b_i'}\big)\ge0 .
\]
It is zero when $Y=Y'$. Thus Lemma~\ref{gordon} applies, with shift
$-\mu B(Y)$ where $\mu=\E\n{k_1}_2$. To pass from finite index sets
to these compact sets, take finite nets of mesh tending to zero.
Continuity gives convergence of the extrema for each realization.
All extrema are bounded in absolute value by a fixed constant
depending on the dimensions times one plus the sum of the absolute
Gaussian entries, so expectations converge as well.

Maximizing over $b$ in the first process produces
$\sum_i\n{G_i x_i}_2+\sum_i g_i r_i$.
For fixed $G_i$, the expectation over $g_i$ of the minimum is at most
the minimum of the expectations. Maximizing in the second process
produces $\ip{H}{Y}_F+\sum_i r_i\n{k_i}_2$, where $H$ has rows
$h_i^{\mathsf T}$. We obtain
\begin{align}
 &\E\min_{\n{Y}_{S_1}\le1}
 \left(\sum_i\n{G_i x_i}_2-\mu B(Y)\right) \notag\\
 &\quad\ge
 \E\min_{\n{Y}_{S_1}\le1}
 \left(\ip{H}{Y}_F+\sum_i r_i(\n{k_i}_2-\mu)\right) \notag\\
 &\quad\ge -\E\n{H}_{\op}
            -\left(n\,\operatorname{Var}(\n{k_1}_2)\right)^{1/2}.
 \label{comparison}
\end{align}
Indeed, $|\ip{H}{Y}_F|\le\n{H}_{\op}\n{Y}_{S_1}$ by expanding a
singular value decomposition of $Y$. The remaining term is bounded
by Cauchy--Schwarz using $\sum_i r_i^2=\n{Y}_F^2\le1$.

Here are elementary bounds for the right side of \eqref{comparison}.
For $R=\n{k_1}_2$ the moments $\E R^2=l$ and $\E R^4=l(l+2)$
follow by independence. H\"older's inequality gives
$\E R^2\le(\E R)^{2/3}(\E R^4)^{1/3}$. It follows that
\[
 \mu\ge l/\sqrt{l+2}\ge\sqrt{l/3},\qquad
 \operatorname{Var}(R)\le l-l^2/(l+2)\le2.
\]
For the unit sphere in $\R^n$ take a $1/2$-net $\mathcal N$ of size
at most $5^n$. This follows by comparing volumes of disjoint open
balls of radius $1/4$ around a maximal separated set with the ball
of radius $5/4$. The supremum of a linear functional in absolute
value on the sphere is at most twice its maximum in absolute value
on the net. Applying this in both variables gives
\[
 \n{H}_{\op}\le4\max_{u,v\in\mathcal N}|u^{\mathsf T}Hv|.
\]
Each scalar is standard Gaussian. For $N$ standard Gaussian random
variables, even dependent, the expected maximum of their absolute
values is at most $\sqrt{2\log(2N)}$. Indeed, for $s>0$ bound the
exponential of $s$ times the maximum by the sum of the exponentials
for both signs, take expectations and apply Jensen's inequality.
Minimizing $\log(2N)/s+s/2$ gives the bound.
Thus $\E\n{H}_{\op}\le4\sqrt{2\log(2\cdot25^n)}\le12\sqrt n$.

Negating \eqref{comparison} now gives
\[
 \E\max_{\n{Y}_{S_1}\le1}
 \left(\mu B(Y)-\sum_i\n{G_i x_i}_2\right)\le14\sqrt n .
\]
The maximum is nonnegative by taking $Y=0$. With probability at
least $1/2$ it is at most $28\sqrt n$. Each $G_i$ has rank $l$
almost surely, since each successive row has a density and avoids
the span of its predecessors. Fix such a realization and take
$U_i=\ker G_i$. For rows in these kernels the sum of output lengths
vanishes. Homogeneity and the lower bound on $\mu$ yield
\eqref{rowbound} since $28\sqrt3<50$.
\end{proof}

\section{Embedding the coordinates}

\begin{proof}[Completion of the proof of Theorem~\ref{main}]
For $m\le n$ the diagonal embedding gives the $\ell_p$ norm
of the coefficients, attaining the lower bound $m^{1-1/p}$.
For any $m\le n^2$, placing the coefficients in distinct matrix
entries gives distortion at most $\sqrt m$. Indeed matrix units
have $S_p$ norm one, and the Frobenius norm of the resulting
matrix is the Euclidean length of the coefficient vector.
This proves the exact formula for $p=2$ by \eqref{euclidean}.

Suppose $m>n$ and put $u=n^a\sqrt\eta$. If $\eta n<2$, then
$u\le\sqrt2$ since $a\le1/2$, so the estimate $\sqrt m$ suffices.
Otherwise set $k=\lceil m/n\rceil$ and $l=n-k$.
Then $l\ge\eta n/2$ and $k\le2m/n$.
Choose orthonormal coordinates on each of the $k$-dimensional
spaces $U_i$ given by Lemma~\ref{rows}. Use any $m$ of the
$nk$ coordinates and set all others to zero. This defines a
linear injection $z\mapsto Y$ by filling each row in its chosen
basis. Each coordinate vector maps to a rank-one matrix of
Frobenius norm one, so $\n{Y}_{S_p}\le\n{z}_1$.
By Cauchy--Schwarz within each row and \eqref{rowbound},
\[
 \n{z}_1
 \le\sqrt{k}\, B(Y)
 \le50\sqrt{kn/l}\,\n{Y}_{S_1}
 \le50\sqrt{kn/l}\, n^{1-1/p}\n{Y}_{S_p}
 \le\frac{100\sqrt m}{u}\n{Y}_{S_p}.
\]
Combining the two constructions gives
$D_p(m,n)\le\sqrt m\min\{1,100/u\}\le101\sqrt m/(1+u)$
in this case. This finishes the proof.
\end{proof}

\section{An explicit half-dimensional counterexample}\label{sec:explicit}

The following construction gives a direct disproof of
Conjecture~72 using only real linear algebra. It suffices to take
$p=1$ and $\delta=1/2$. Our aim here is an explicit sequence of
subspaces for which the distance divided by $n$ tends to zero.

\begin{theorem}\label{explicit}
Let $d$ be a positive integer, $n=2d\cdot 2^d$ and $m=n^2/2$.
There is a linear map $T\colon\R^m\to S_1^n$ such that
\begin{equation}\label{cliff-bounds}
 \frac{2d^{1/4}}{n}\n{z}_1
 \ \le\ \n{Tz}_{S_1}\ \le\ \sqrt{2}\,\n{z}_1
 \qquad(z\in\R^m).
\end{equation}
In particular $X=T(\R^m)$ has dimension $m$ and
$\BM(\ell_1^m,X)/n\le 1/(\sqrt{2}\,d^{1/4})\to0$
as $d\to\infty$.
\end{theorem}

For an arbitrary matrix $Y$ with rows $x_i^{\mathsf T}$, the
sum of the Euclidean lengths $\sum_i\n{x_i}_2$ is at most
$\sqrt n\,\n{Y}_{S_1}$ by Cauchy--Schwarz. A rank-one matrix with
identical rows attains equality. The construction below forces an
improvement by a factor of $d^{1/4}$ while keeping half the degrees
of freedom in each row.

\subsection{A row estimate}

Write $[d]=\{1,\ldots,d\}$.
Suppose $d$ divides $n$ and $g$ assigns to each row index $i$
a label $g(i)\in[d]$, with each label used $n/d$ times.

\begin{lemma}\label{cliff-rows}
Let $Q_1,\ldots,Q_d$ be real symmetric $n\times n$ matrices with
$Q_j^2=I$ and $Q_jQ_k=-Q_kQ_j$ whenever $j\ne k$.
If the rows $x_i^{\mathsf T}$ of $Y\in\R^{n\times n}$ satisfy
$Q_{g(i)}x_i=x_i$, then
\begin{equation}\label{cliff-rowbound}
 \sum_i\n{x_i}_2\le \frac{\sqrt n}{d^{1/4}}\n{Y}_{S_1}.
\end{equation}
\end{lemma}

\begin{proof}
For every $v\in\R^n$ the vectors $Q_jv$ have length $\n{v}_2$
and are pairwise orthogonal, since $Q_jQ_k$ is skew-symmetric
for $j\ne k$. Bessel's inequality therefore gives
\begin{equation}\label{cliff-bessel}
 \sum_{j=1}^d\ip{u}{Q_jv}^2\le\n{u}_2^2\n{v}_2^2
 \qquad(u,v\in\R^n).
\end{equation}
For $v=0$ both sides vanish.

Take a real singular value decomposition $Y=U\Sigma V^{\mathsf T}$.
Set $A=U\Sigma^{1/2}$ and $B=V\Sigma^{1/2}$. Thus
\[
 Y=AB^{\mathsf T},\qquad
 \n{A}_F^2=\n{B}_F^2=\tr\Sigma=\n{Y}_{S_1}.
\]
Put $c_j=\n{B^{\mathsf T}Q_jB}_F$.
Writing $b_h$ for the columns of $B$ and using \eqref{cliff-bessel} gives
\begin{equation}\label{cliff-sumc}
 \sum_{j=1}^d c_j^2
 =\sum_{h,k}\sum_{j=1}^d\ip{b_h}{Q_jb_k}^2
 \le\sum_{h,k}\n{b_h}_2^2\n{b_k}_2^2=\n{B}_F^4.
\end{equation}
If $a_i^{\mathsf T}$ is row $i$ of $A$, then $x_i=Ba_i$.
The row constraint and Frobenius Cauchy--Schwarz give
\[
 \n{x_i}_2^2=\ip{x_i}{Q_{g(i)}x_i}
 =a_i^{\mathsf T} B^{\mathsf T}Q_{g(i)}B a_i
 \le c_{g(i)}\n{a_i a_i^{\mathsf T}}_F
 =c_{g(i)}\n{a_i}_2^2 .
\]
By two applications of Cauchy--Schwarz and \eqref{cliff-sumc},
\begin{align*}
 \left(\sum_i\n{x_i}_2\right)^2
 &\le \left(\sum_i c_{g(i)}\right)\left(\sum_i\n{a_i}_2^2\right)
 =\frac nd\left(\sum_{j=1}^d c_j\right)\n{A}_F^2\\
 &\le\frac{n}{\sqrt d}\n{B}_F^2\n{A}_F^2
 =\frac{n}{\sqrt d}\n{Y}_{S_1}^2.
\end{align*}
Taking square roots proves \eqref{cliff-rowbound}.
\end{proof}

\subsection{Signed bit flips}

\begin{proof}[Proof of Theorem~\ref{explicit}]
Index rows and columns by
$I=([d]\times\{0,1\})\times\{0,1\}^d$ and put $g((a,b),w)=a$.
Set $J=[d]\times\{0,1\}^d$. Grouping the coordinates by the bit $b$
identifies $\R^I$ isometrically with the Euclidean direct sum
$\R^J\oplus\R^J$.

Write $w^{(j)}$ for the word obtained by flipping bit $j$ of $w$.
On the standard basis of $\R^J$ define
\[
 R_j e_{a,w}=(-1)^{\sum_{k<j} w_k}e_{a,w^{(j)}} .
\]
Each signed permutation $R_j$ squares to the identity because
its sign is unchanged when bit $j$ is flipped. It is orthogonal
and hence symmetric. For $j<k$, flipping bit $j$ reverses the sign
in $R_k$, whereas flipping bit $k$ leaves the sign in $R_j$ unchanged.
The underlying flips commute, so $R_jR_k=-R_kR_j$.
Consequently the matrices
\[
 Q_j=\begin{pmatrix}0&R_j\\R_j&0\end{pmatrix}
\]
are symmetric involutions on $\R^I$ and anticommute in pairs.
The vector $(u,R_ju)$ is fixed by $Q_j$ for each $u\in\R^J$.

Use the pairs $(i,t)\in I\times J$ as the $m$ coordinates of $z$,
and write $z_i=(z_{i,t})_{t\in J}$. Define $Tz$ by prescribing
row $i$ to be $x_i^{\mathsf T}$, where
\[
 x_i=(z_i,R_{g(i)}z_i).
\]
Then $\n{x_i}_2=\sqrt{2}\,\n{z_i}_2$.
The matrix $e_i x_i^{\mathsf T}$ has rank at most one and trace norm
$\n{x_i}_2$. Summing over rows gives
\[
 \n{Tz}_{S_1}\le\sum_i\n{x_i}_2
 =\sqrt{2}\sum_i\n{z_i}_2\le\sqrt{2}\,\n{z}_1 .
\]
Conversely, $Q_{g(i)}x_i=x_i$ and each label occurs exactly $n/d$
times. Cauchy--Schwarz in each row and Lemma~\ref{cliff-rows} yield
\[
 \n{z}_1\le\sqrt{n/2}\sum_i\n{z_i}_2
 =\frac{\sqrt{n}}{2}\sum_i\n{x_i}_2
 \le \frac{n}{2d^{1/4}}\n{Tz}_{S_1}.
\]
This proves \eqref{cliff-bounds}.
\end{proof}

\paragraph{Formal verification.}
The accompanying Lean~4 project proves the counterexample in this
section. It defines the trace norm using the eigenvalues of the Gram
matrix and takes both operator norms on the respective closed unit
balls. The declarations \texttt{Schatten.explicit\_section} and
\texttt{Schatten.counterexample} establish the dimension, the distance
bound and the failure of every positive uniform lower bound. In the
formal proof one pairs the two halves of each row directly. In the
notation of Lemma~\ref{cliff-rows}, write $B_0,B_1$ for the two row
blocks of $B$. The corresponding weights
$\widetilde c_j=\n{B_1^{\mathsf T}R_j B_0}_F$ satisfy
\[
 \sum_j\widetilde c_j^2
 \le \n{B_1}_F^2\n{B_0}_F^2\le \tfrac14\n{B}_F^4 .
\]
Here Bessel's inequality applies to the $R_j$ themselves. Since
$z_i=B_0a_i$ and $R_{g(i)}z_i=B_1a_i$, pairing the latter identity
with $R_{g(i)}B_0a_i$ yields
$\n{z_i}_2^2\le \widetilde c_{g(i)}\n{a_i}_2^2$.
This gives exactly the bound in Theorem~\ref{explicit}.
The optimal distortion formula in Theorem~\ref{main} is proved
on paper only.

\paragraph{AI disclosure.}
Siyuan Li set the research goals and acceptance criteria.
OpenAI Codex with GPT models developed the proofs, drafted the
manuscript and wrote the Lean code. No independent human peer review is claimed.

\end{document}